\documentclass[11pt,a4paper]{article}
\usepackage[margin=29mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Split Thue equations with strictly increasing degrees and a diameter criterion for units},pdfauthor={Pengcheng Chen}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\one}{\mathbf 1}
\newcommand{\dd}{\mathrm d}
\newcommand{\PP}{\mathcal P}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\adj}{adj}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\title{Split Thue equations with strictly increasing degrees\\
and a diameter criterion for units}
\author{Pengcheng Chen}
\date{}

\newtheorem{supptheorem}{Theorem}
\newtheorem{supplemma}{Lemma}
\newtheorem{suppproposition}{Proposition}

\begin{document}
\maketitle
\begin{abstract}
Let $d\ge3$ and let $x_0=0,x_1,\ldots,x_{d-1}$ be complex polynomials
with $0<\deg x_1<\cdots<\deg x_{d-1}$. We classify the polynomial
solutions of $\prod_i(X-x_iY)+Y^d=\xi$ for every $\xi\in\C^\times$.
A differential degree bound reduces the cubic case to three polynomial
divisions, proving that Ziegler's two exceptional families are exhaustive.
For $d\ge4$ all solutions are trivial. The degree bound settles $d\ge7$
by linear inequalities. In degrees four through six a residue identity
and the valuation at $3$ exclude the eleven remaining primitive degree vectors.

Independently, let $a_0,\ldots,a_{d-1}$ be distinct integers, $d\ge2$.
If their diameter is at least $2(4d)^{2d}$ and $\theta$ is a root of
$\prod_i(S-a_i)\pm1$, we prove that any $d-1$ of the $\theta-a_i$ form a basis
of $\Z[\theta]^\times/\{\pm1\}$. Combining these two results with the
specialization theorem of Amoroso, Masser and Zannier gives an
effective classification of the integral solutions with right side
$1$ for fixed integral polynomial parameters at all sufficiently
large positive integers.
\end{abstract}

\section{Introduction}
Unless otherwise specified, let $d\ge3$. Put $n=d-1$, $x_0=0$ and fix $x_i\in\C[T]$ with
\[
 0<d_1<\cdots<d_n,\qquad d_i=\deg x_i .
\]
For $\xi\in\C^\times$ consider
\begin{equation}\label{eq:thue}
 F_T(X,Y)=\prod_{i=0}^{n}(X-x_iY)+Y^d=\xi .
\end{equation}
Call $(a,0)$ and $(ax_i,a)$, $0\le i\le n$, with $a^d=\xi$, trivial.

\begin{theorem}\label{t:main}
For $d\ge4$ the only solutions of \eqref{eq:thue} in $\C[T]^2$
are the $d(d+1)$ trivial ones. For $d=3$, write $x=x_1$, $y=x_2$.
The additional solutions are precisely $a$ times the indicated pair,
where $a^3=\xi$ and $x$ is nonconstant.
\[
\begin{array}{c|ll}
y & X/a & Y/a\\ \hline
x^4-2x & 1-x^3 & x^8-3x^5+3x^2\\
x^4+3x & x^9+3x^6+4x^3+1 & x^8+3x^5+3x^2
\end{array}
\]
\end{theorem}

In the cubic case, for fixed nonconstant $x$ and fixed $\xi\ne0$, there are
exactly six nontrivial triples $(y,X,Y)$ as $y$ ranges over polynomials
of degree greater than $\deg x$.

Our second main result, Theorem~\ref{t:diam}, concerns integer orders
in every degree $d\ge2$. For distinct integers $a_0,\ldots,a_{d-1}$,
put $D=\max_{i,j}|a_i-a_j|$. If $\theta$ is a root of
$\prod_i(S-a_i)+\epsilon$ with $\epsilon=\pm1$, then
\[
 D\ge 2(4d)^{2d}\quad\Longrightarrow\quad
 \Z[\theta]^\times=\{\pm1\}\langle\theta-a_0,\ldots,\theta-a_{d-1}\rangle .
\]
The bound allows some gaps to remain equal to one. The proof uses
the same interpolation lemma as the polynomial unit argument and
is independent of the classification.

The two results give the following arithmetic application via
\cite[Theorem~1.2]{AMZ2}.

\begin{theorem}\label{t:integer}
Let $d\ge3$, $x_0=0$ and $x_i\in\Z[T]$ with
$0<\deg x_1<\cdots<\deg x_{d-1}$. There is an effectively computable
$t_0$ depending on these polynomials such that for every integer $t\ge t_0$
all integral solutions of $F_t(X,Y)=1$ are obtained by evaluating
the list in Theorem~\ref{t:main} with $\xi=1$ and $a\in\Z$.
\end{theorem}

Thomas's question for monic integral parameters \cite{T}, in the formulation
of \cite[pp.~897--899]{AMZ}, concerns eventual triviality at positive
integers. Heuberger \cite[Theorem~1]{H} treated families subject to
further degree conditions, with a different sign convention.
Ziegler \cite[p.~291]{Z3} exhibited the cubic exceptions and proposed
their exhaustiveness in Conjecture~1. His reduction left 388 coefficient
equations to consider \cite[p.~306]{Z3}. In general degree he proved
triviality over function fields under the extra hypothesis
$d_n>c_d d_{n-1}$ for an explicit $c_d$ \cite[Theorem~1]{Z}.
Theorem~\ref{t:main} removes that separation condition for $d\ge4$ and
establishes the cubic assertion for positive strictly increasing degrees.
A translation of the centers by $-\kappa_0$ is allowed whenever
the differences $\kappa_i-\kappa_0$ can be put in the required order,
by replacing $X$ with $X-\kappa_0Y$.

For three distinct centers in $\Z[T]$, Amoroso, Masser and Zannier \cite[Theorem~1.1]{AMZ} proved effective specialization to a
finite set of polynomial solutions. For the two exceptional families,
Bennett and Ghadermarzi \cite[Theorem~1.2 and Section~2]{BG} determined
the integral solutions for every integer value of $x$, using an integral
change of variables to pass between the families. The cubic part of
Theorem~\ref{t:main} excludes any other nontrivial polynomial solutions
over $\C[T]$ under our degree hypotheses.

Sections~\ref{s:units}--\ref{s:height} reduce the polynomial problem
to integral exponents and bound $\deg Y$. In degree three the reader
can pass directly from Proposition~\ref{p:height} to
Section~\ref{s:cubic}. For degrees four through six,
Sections~\ref{s:res} and~\ref{s:finish} use the first correction to
the roots at infinity to obtain a nonzero residue contribution.
Comparing terms of the same weight rules out the remaining vectors.

Section~\ref{s:int} proves Theorem~\ref{t:diam} and verifies the
unit index condition of \cite[Theorem~2.2]{AMZ}, with the corrected
hypotheses of \cite[Theorem~1.2 and Section~10]{AMZ2}.
The supplementary appendix below gives alternative proofs of the lifting step,
including a proof by linear forms in logarithms for monic parameters.

\section{Units in the polynomial order}\label{s:units}
Write $u=T^{-1}$, $f(S)=\prod_{i=0}^n(S-x_i)+1$ and
\[
 d_{ij}=\deg(x_i-x_j)\ (i\ne j),\qquad d_{ii}=0,\quad
 S_i=\sum_jd_{ij},\qquad \Delta_i=\prod_{j\ne i}(x_i-x_j).
\]
Degree in $\C((u))$ means $-\ord_u$. We give the unit argument for
any distinct polynomial centers having at least one nonconstant
difference. Its graph estimate will also be used over the integers.
For the cubic unit basis under the strict degree hypotheses see
\cite[Proposition~4]{Z3}. In general degree Ziegler
\cite[Section~3]{Z} bounds the index of the subgroup generated modulo
constants by $\beta-x_i$ for a root $\beta$ of $f$.
Here we obtain index one by choosing the interpolation nodes to suit
the degree of the unit representative.

\begin{lemma}\label{l:root}
The polynomial $f$ is irreducible over $\C(T)$ and has distinct roots
$\beta_i=x_i+(-1+O(u))/\Delta_i$ in $\C((u))$.
For $j\ne i$, both $\beta_i-x_j$ and $\beta_i-\beta_j$ have degree $d_{ij}$.
\end{lemma}
\begin{proof}
The graph of positive weights is connected, since centers differing by
a constant form classes with positive weights between classes. Thus
$S_i>0$. Substituting $S=x_i+Z/\Delta_i$ gives
$1+Z\prod_{j\ne i}(1+Z/(\Delta_i(x_i-x_j)))$.
Modulo $u$ this is $1+Z$, so the simple root lifts uniquely.
The difference assertions follow. For a nontrivial monic factorization
$f=gh$, Gauss's lemma gives polynomial coefficients. Take a positive
edge $ij$ joining the two sets of roots, with $g(\beta_i)=h(\beta_j)=0$.
Then $\deg g(x_j)\ge d_{ij}>0$ whereas $g(x_j)$ divides $1$.
\end{proof}

For symmetric weights $w_{ij}\ge0$ with zero diagonal and connected
positive graph, write $L_w$ for the Laplacian,
$E(z)=z^{\mathsf t}L_w z=\sum_{i<j} w_{ij}(z_i-z_j)^2$.
Write $w(i,J)=\sum_{j\in J}w_{ij}$ and
$C(A)=\sum_{i\in A}w(i,A^c)$.

The cut inequality below is the usual nearest-point inequality for
the cut lattice in the unweighted case \cite[Proposition~3.12]{AE}.
We use it with real weights to select a set of prescribed size.
The lemma holds for $d\ge2$.

\begin{lemma}\label{l:cut}
Fix a coordinate $h$. For real $z$ with $z_h=0$ choose an integral $m$
with $m_h=0$ minimizing $E(e)$, $e=z-m$. Put $v=-L_w e$.
For each nonempty proper $A$,
$|v(A)|\le C(A)/2$, where $v(A)=\sum_{i\in A}v_i$.
The range of $e$ is at most $(d-1)/2$. For any $2\le s\le d$
some set $J$ of size $s$ satisfies
\begin{equation}\label{eq:margin}
 w(i,J)-v_i\ \ge\ \frac{\min_{\varnothing\ne A\subsetneq\{0,\ldots,n\}} C(A)}
 {2(d-s+1)}
 \quad(i\in J).
\end{equation}
\end{lemma}
\begin{proof}
The pinned quadratic form is positive definite. Comparison with
$e\pm\one_A$, subtracting a constant vector if necessary, gives the
cut inequality. For a gap between consecutive sorted entries of $e$,
take $A$ above the gap. Then $-v(A)$ is at least the gap times $C(A)$,
so every gap is at most $1/2$.
Maximize $\sum_{i,j\in J,\ i<j}w_{ij}-v(J)$ over sets of size $s$.
For $i\in J$ put $B=J\setminus\{i\}$, $A=B^c$. Replacing $i$ by any
$k\in A$ gives $w(i,B)-v_i\ge w(k,B)-v_k$.
Summing over $k$ proves \eqref{eq:margin}.
\end{proof}

\begin{proposition}\label{p:units}
For any root $\beta$ of $f$, the units of $\C[T][\beta]$ modulo
$\C^\times$ have as a basis any $d-1$ of the $\beta-x_i$.
\end{proposition}
\begin{proof}
Their product is $-1$, and their vectors of conjugate degrees are
the columns of $-\mathcal L$, with $\mathcal L=L_{(d_{ij})}$.
The degree vector of a unit has sum zero by its norm, so equals
$-\mathcal L z$ with $z_h=0$. Divide the unit by the product with
exponents $m$ in Lemma~\ref{l:cut}. The resulting unit $P(\beta)$
has conjugate degrees $v_i$, with $P\in\C[T][S]$ of degree $r<d$ in $S$.
If $r>0$, take $s=r+1$ in that lemma. Interpolation gives
\[
 [S^r]P=\sum_{i\in J}\frac{P(\beta_i)}
                  {\prod_{j\in J\setminus\{i\}}(\beta_i-\beta_j)} .
\]
Every summand has negative degree, impossible for a nonzero polynomial
on the left. For $r=0$ the norm forces $P\in\C^\times$.
Relations follow from $\ker\mathcal L=\mathbb R\one$.
\end{proof}

\section{The distinguished root and the exponents}\label{s:mark}
Return to the strict degree assumptions. If $Y=0$ the assertion follows
at once. If $Y$ is a nonzero constant, the product in \eqref{eq:thue}
is constant. A nonzero product would make every factor constant,
contrary to $x_1Y$ being nonconstant. A zero product gives a trivial
solution. Assume henceforth $L=\deg Y>0$.

The norm of $\eta=X-\beta Y$ is $\xi$, so the adjugate of its
multiplication matrix gives its inverse in the order. Write
\[
 \eta_i=X-\beta_iY=\lambda\prod_{j=0}^n(\beta_i-x_j)^{m_j},
 \qquad \lambda\in\C^\times,\quad m_j\in\Z .
\]
The degrees $v_i=\deg\eta_i$ sum to zero. Since the pairwise
differences have positive degrees $L+d_{ij}$, precisely one index $r$
has negative degree. Thus
\[
 v_i=L+d_{ir}\ (i\ne r),\qquad v_r=-nL-S_r,\qquad
 -\mathcal L(m-e_r)=L\one-dL e_r .
\]
Here $e_i$ are coordinate vectors. Now $d_{ij}=d_{\max(i,j)}$ for
distinct indices. For $1\le i\le n$ put
\[
 C_i=S_i+d_i=(i+1)d_i+\sum_{j>i}d_j,\qquad p_i=\sum_{j<i}e_j-i e_i .
\]
The first $i$ entries of $\mathcal Lp_i$ are $C_i$, the next is
$-i C_i$, and the rest vanish. Consequently
\begin{equation}\label{eq:mode}
 C_i p_i^{\mathsf t}(m-e_r)=dL p_i(r).
\end{equation}

\begin{lemma}\label{l:r}
One may take $r=0$ after possibly translating by $-x_1$ and
interchanging the first two centers.
\end{lemma}
\begin{proof}
If $r\ge2$, normalize $m_0=0$ by a common shift of the exponents.
Equation~\eqref{eq:mode} successively gives $m_j=0$ for $j<r$ and
$m_r-1=dL/C_r>0$. Put $F_i=\eta_i/(\beta_i-x_r)$ for $i=0,1$.
From $\eta_i=\eta_r+(\beta_r-\beta_i)Y$ we get
$F_i/(-Y)=1+O(u^{S_r+d_r})$.
On the other hand,
\[
 \frac{F_1}{F_0}
 =\prod_{j\ge r}\left(1+\frac{\beta_1-\beta_0}{\beta_0-x_j}\right)^{m_j-\one_{j=r}}
 =1-(m_r-1)\frac{x_1}{x_r}+o(T^{d_1-d_r}).
\]
Only the linear term for $j=r$ reaches that degree, which exceeds
$-S_r-d_r$. This is impossible. If $r=1$, replace $X$ by $X-x_1Y$,
and the centers by $0,-x_1,x_2-x_1,\ldots,x_n-x_1$.
The translated roots $\beta_i-x_1$ undergo the same permutation,
so the conjugates of $\eta$ are permuted and the new index is zero.
\end{proof}

Normalize $m_1=0$. From \eqref{eq:mode} and consecutive differences,
\begin{align}
 D_i&=\frac{dL}{C_i}=m_0-1-im_i+\sum_{1\le j<i}m_j,\quad
 D_n=q=\frac{L}{d_n},\quad m_0=1+D_1,\label{eq:di}\\
 g_i&=m_i-m_{i-1}=(D_{i-1}-D_i)/i>0\quad(2\le i\le n).\label{eq:gi}
\end{align}
All these numbers are integers, and strictness follows from
$C_i-C_{i-1}=i(d_i-d_{i-1})$. Row $i$ of the Laplacian identity gives
\begin{equation}\label{eq:row}
 L=D_i d_i+\sum_{j>i}(m_j-m_i)d_j\qquad(1\le i\le n).
\end{equation}

\section{A differential degree bound}\label{s:height}
\begin{proposition}\label{p:height}
We have
\[
 L+1\le\sum_{i=1}^n B_i d_i,\qquad
 B_i=\frac{i(d-2)^2+\binom i2}{\binom d3},\qquad
 \sum_{i=1}^n B_i=3d-5 .
\]
\end{proposition}
\begin{proof}
For $I=\{i,j,k\}$ with $i<j<k$ put
\[
 A=(\beta_j-\beta_k)\eta_i,\quad B=(\beta_k-\beta_i)\eta_j,\quad
 C=(\beta_i-\beta_j)\eta_k,\qquad W_I=A'B-AB',
\]
where the prime denotes differentiation in $T$. We have $A+B+C=0$.
The degrees $a=v_i+d_k$ and $b=v_j+d_k$ of $A,B$ satisfy $a<b$,
including $i=0$. Hence the leading coefficient of $W_I$ at degree
$a+b-1$ is $(a-b)$ times the product of their leading coefficients,
which is nonzero in characteristic zero.

Set
\[
 V_I=\prod_{\substack{h<l\\\{h,l\}\cap I\ne\varnothing}}(\beta_h-\beta_l),
 \qquad U_I=\frac{V_I W_I}{\eta_i\eta_j\eta_k}.
\]
These expressions are integral over $\C[T]$. Indeed,
$\beta_h'=-f_T(\beta_h)/\prod_{l\ne h}(\beta_h-\beta_l)$,
and each term of $W_I$ has at most one root derivative, with index
in $I$. Its denominator divides $V_I$ up to sign. The inverse
of the product of three units is $\xi^{-1}\prod_{h\notin I}\eta_h$.
Differentiation commutes with automorphisms of the splitting field
by uniqueness of extension. Reordering a triple changes $W_I$ at
most by sign since $A+B+C=0$. Thus $\prod_I U_I^2$ is Galois
invariant and integral, hence a nonzero polynomial in $T$.

Since $v_k=L+d_k$, one has $\deg U_I=\deg V_I+d_k-L-1$.
Each edge occurs $\binom d3-\binom{d-2}3=(d-2)^2$ times,
the sum of all edge degrees is $\sum i d_i$, and $i$ occurs as
maximum in $\binom i2$ triples. Taking the degree of the product
proves the bound. Summing the coefficients gives the stated sum.
\end{proof}

\subsection{Degrees at least seven}
Here $D_i=q+\sum_{j>i}jg_j$, so $D_1,D_2,D_3,D_4$ are at least
$21,19,16,12$, respectively. Add the first four rows of
\eqref{eq:row} with weights $65,2,2,1$. Using $m_j-m_i\ge j-i$ gives
\[
 70L\ge 65D_1d_1+(65+2D_2)d_2+(132+2D_3)d_3
 +(201+D_4)d_4+\sum_{i=5}^n(70i-79)d_i .
\]
For $i=1,\ldots,5$ the coefficients on the right are at least
$1365,103,164,213,271$, while $70B_i$ are at most
$50,102,156,212,270$. Indeed $6i(d-2)/(d(d-1))+\binom i2/\binom d3$
decreases with $d\ge7$. For $i\ge6$,
$B_i/i\le3(2d-3)/(d(d-1))\le11/14$,
so $70i-79-70B_i\ge15i-79>0$. This contradicts
Proposition~\ref{p:height}.

\subsection{The finite list in degrees four to six}\label{s:sieve}
Write $z_i=d_i/d_n$. Then $1\le q\le3d-6$,
$D_1<dq$ since $C_1>d_n$, and
\begin{equation}\label{eq:back}
 (D_n,z_n)=(q,1),\qquad D_{i-1}=D_i+ig_i,\qquad
 z_{i-1}=z_i-\frac{dqg_i}{D_iD_{i-1}}.
\end{equation}
The last equality follows by subtracting consecutive $C_i$.
For $i=n,\ldots,2$, retain each positive integer $g_i$ for which
\[
 D_{i-1}<dq,\quad z_{i-1}>0,\qquad
 q<z_{i-1}\sum_{j<i}B_j+\sum_{j\ge i}B_j z_j .
\]
Replacing every unknown smaller degree by $z_{i-1}$ increases the
height upper bound, so this test is necessary.
For a short check by hand set
\[
 x=z_i-\max\left(0,\frac{q-\sum_{j\ge i}B_j z_j}{\sum_{j<i}B_j}\right).
\]
There is no extension if $x\le0$. Otherwise take precisely
\[
 1\le g_i\le
 \min\left(\left\lfloor\frac{dq-1-D_i}{i}\right\rfloor,
           \left\lceil\frac{D_i^2 x}{dq-iD_i x}\right\rceil-1\right).
\]
Indeed the drop in \eqref{eq:back} must be less than $x$, and
$(i+1)z_i+\sum_{j>i}z_j=dq/D_i$ gives a positive denominator.
The counts after each step, with one digit for each successive $q$
starting at $1$, are
\[
\begin{array}{c|cccc}
d&1&2&3&4\\ \hline
4&012210&001310&-&-\\
5&012321100&001332000&000121000&-\\
6&012332111000&001354100000&000123200000&000001100000
\end{array}
\]
For example, for $d=5$, $q=5$, $(g_4,g_3,g_2)=(2,1,1)$ gives
$D=(18,16,13,5)$ and $z=(89,414,864,3744)/3744$.
Clear denominators in $z$ to obtain a primitive integer vector $W$.
Recover $m$ by \eqref{eq:di}--\eqref{eq:gi}.
Table~\ref{tab:rays} gives all retained rows. The last two columns
will be used in Section~\ref{s:finish}.

\begin{table}[htbp]
\centering\small
\caption{Possible primitive degree vectors. The entries of $m$ start at index zero.}
\label{tab:rays}
\begin{tabular}{@{}ccllrr@{}}
\toprule
Row&$q$&$W$&$m$&$\PP$&$M$\\\midrule
$Q_1$&3&$(1,4,12)$&$(9,0,1,2)$&18&42\\
$Q_2$&4&$(11,27,63)$&$(10,0,1,2)$&112&$896/3$\\
$Q_3$&4&$(1,33,77)$&$(12,0,2,3)$&112&$1120/3$\\
$Q_4$&4&$(1,3,15)$&$(13,0,1,3)$&20&$220/3$\\
$Q_5$&5&$(1,2,4)$&$(11,0,1,2)$&8&24\\\midrule
$P_1$&4&$(9,169,429,1144)$&$(14,0,1,2,3)$&1760&5280\\
$P_2$&5&$(97,322,672,1512)$&$(15,0,1,2,3)$&2700&8775\\
$P_3$&5&$(89,414,864,3744)$&$(19,0,1,2,4)$&5200&22100\\
$P_4$&6&$(3,7,13,26)$&$(16,0,1,2,3)$&52&182\\\midrule
$S_1$&6&$(1,34,78,150,330)$&$(21,0,1,2,3,4)$&594&$11286/5$\\
$S_2$&7&$(23,87,171,304,608)$&$(22,0,1,2,3,4)$&1216&4864\\
\bottomrule
\end{tabular}
\end{table}

\section{The residue at the first correction term}\label{s:res}
We use this argument for $4\le d\le6$. The identity also holds for $d=3$.
Write $(d_i)_{i=1}^n=kW$ with $W=(w_i)$ primitive and
$k\in\Z_{>0}$. Put $\ell=L/k=qw_n$. By irreducibility and the
unit representation,
\begin{equation}\label{eq:rem}
 P(S)=\prod_{j=0}^n(S-x_j)^{m_j}\equiv A_0+B_0 S\pmod f,
 \qquad A_0=\lambda^{-1}X,\quad B_0=-\lambda^{-1}Y .
\end{equation}
Use indices $1,\ldots,n$ for the upper triangular matrix
$H$ with diagonal $D_i$ and entries $H_{ij}=m_j-m_i$ for $i<j$.
Equation~\eqref{eq:row} gives $HW=\ell\one$. Set
\[
 \Sigma=\sum_i w_i,\quad \PP=\Sigma+w_1,\quad
 p_h=w_{h+1}-w_h\ (1\le h<n),\qquad \delta=\min_h p_h .
\]
Since $\deg B_0=k\ell$, write $B_0=\rho u^{-k\ell}(1+v)$ with
$\rho\in\C^\times$ and $v\in u\C[[u]]$. Choose $\alpha^\ell=\rho^{-1}$
and put $t=\alpha u^k(1+v)^{-1/\ell}$.
The binomial series gives $t\in\C[[u]]$ with $t^{-\ell}=B_0$ and
$\ord_u t=k$. Each $x_it^{w_i}$ is a unit of $\C[[u]]$. Taking its
constant term $a_i$ and the formal logarithm of $x_it^{w_i}/a_i$ gives
\[
 x_i=a_it^{-w_i}\exp U_i,\qquad
 a_i\in\C^\times,\quad U_i\in u\C[[u]].
\]
All order comparisons after substituting $t=t(u)$ are $u$-adic.

\subsection{Precision of the slope}
Put $\gamma_i=P(\beta_i)$, $\varepsilon_i=\beta_i-x_i$. For $i\ge1$
the root equation and \eqref{eq:rem} give
\begin{align}
 B_0&=\frac{\gamma_i}{\beta_i}\frac{1-\gamma_0/\gamma_i}{1-\beta_0/\beta_i},
 \label{eq:slope}\\
 \gamma_i/\beta_i
 &=(-1)^{m_i}\beta_i^{m_0-m_i-1}
    \prod_{j\ge1,\ j\ne i}(\beta_i-x_j)^{m_j-m_i}.\notag
\end{align}
Let $Q_i$ be the last expression with $\beta_i$ replaced by $x_i$.
Each factor changes relatively by $O(u^{S_i+kw_i})$ or less, since
$S_i=k(\Sigma+\sum_{1\le j<i}(w_i-w_j))$ and each relevant difference
has degree at least $kw_i$.
The orders of $\gamma_0/\gamma_i$ and $\beta_0/\beta_i$ are respectively
$k(d\ell+\Sigma+w_i)$ and $k(\Sigma+w_i)$.
Thus $B_0/Q_i=1+O(u^{k(\Sigma+w_i)})$.
Comparison of leading terms yields
\begin{equation}\label{eq:torsion}
 \prod_{j=1}^n a_j^{H_{ij}}=(-1)^{m_i+\sum_{j>i}(m_j-m_i)}.
\end{equation}
Since $H$ is nonsingular, raising to powers given by its adjugate shows
that all $a_i$ are roots of unity.

Put $s_h=\lambda_h t^{p_h}$ with $\lambda_h=a_h/a_{h+1}$,
$s_{ij}=s_i\cdots s_{j-1}$ for $i<j$, and set
\[
 \Psi(V,s)=-\sum_{i<j}(m_j-m_i)(e_i-e_j)
              \log(1-s_{ij}\exp(V_i-V_j)).
\]
All indices here start at one. For $i<j$ we have
$x_i/x_j=s_{ij}\exp(U_i-U_j)$. Factoring the center of larger degree
out of each difference in $Q_i$ and using $HW=\ell\one$ and
\eqref{eq:torsion} gives
\[
 \log(Q_i/B_0)=(HU)_i-\Psi_i(U,s).
\]
Thus $HU=\Psi(U,s)+O(u^{k\PP})$. Each $s_{ij}$ has order at least
$k\delta$, so $U=O(u^{k\delta})$ since $H$ is invertible and $\delta<\PP$.

To determine the first possible error, the root equation gives
\[
 \varepsilon_i=-\Delta_i^{-1}
 \prod_{j\ne i}(1+\varepsilon_i/(x_i-x_j))^{-1}
 =-\Delta_i^{-1}(1+O(u^{k\PP})).
\]
Indeed $S_i+d_{ij}\ge k\PP$ for every distinct pair, including $i=0$.
Writing $R=(x_1^2 x_2\cdots x_n)^{-1}$, we have, modulo
$O(u^{k(\PP+\delta)})$,
\[
 R\equiv t^\PP/(a_1^2a_2\cdots a_n),\quad
 \varepsilon_1/x_1\equiv(-1)^nR,\quad
 \beta_0/\beta_1\equiv(-1)^{n+1}R .
\]
Put $N=\PP+\delta$. For $j>1$ the relative change in the factor
$\beta_1-x_j$ has order $S_1+kw_j\ge kN$. The ratio
$\gamma_0/\gamma_1$ has order $k(d\ell+\PP)>kN$, and
$2\PP\ge N$. Thus \eqref{eq:slope} and $m_1=0$ give
\[
 \frac{B_0}{Q_1}
 =1+D_1\frac{\varepsilon_1}{x_1}+\frac{\beta_0}{\beta_1}+O(u^{kN})
 =1+\tau t^\PP+O(u^{kN}),\qquad
 \tau=\frac{(-1)^n(D_1-1)}{a_1^2a_2\cdots a_n}.
\]
For $i>1$ we already have $B_0/Q_i=1+O(u^{kN})$ since
$w_i\ge w_1+\delta$. Taking logarithms of the reciprocals yields
\begin{equation}\label{eq:log}
 HU=\Psi(U,s)-\tau e_1 t^\PP+O(u^{k(\PP+\delta)}).
\end{equation}

\subsection{A necessary identity}
First regard the $s_h$ as independent variables. There is a unique
solution $\widehat U\in\Q[[s]]^n$ with zero constant term to
$H\widehat U=\Psi(\widehat U,s)$, since $H^{-1}\Psi$ improves agreement
by one total degree. Write $U^\circ$ for its value at
$s_h=\lambda_ht^{p_h}$. After this substitution let
$\Phi(V)=H^{-1}\Psi(V,s)$ for $V\in(u\C[[u]])^n$.
With the order of a vector defined as the minimum of its component
orders, we have
\[
 \ord_u(\Phi(V)-\Phi(V'))\ge \ord_u(V-V')+k\delta .
\]
Indeed the difference of the exponentials has order at least
$\ord_u(V-V')$, and multiplication by $s_{ij}$ gains at least
$k\delta$ before the logarithm is taken.

Put $A=U-U^\circ$. Applying $H^{-1}$ to \eqref{eq:log} and subtracting
$U^\circ=\Phi(U^\circ)$ gives
\[
 A=\Phi(U)-\Phi(U^\circ)-\tau H^{-1}e_1t^\PP+O(u^{kN}).
\]
If $\ord_u A<k\PP$, every term on the right has strictly higher order,
a contradiction. Hence the difference of the two $\Phi$ terms has
order at least $kN$. Since $He_1=D_1e_1$, we obtain
\begin{equation}\label{eq:exact}
 U=U^\circ-\frac{\tau}{D_1}e_1t^\PP+O(u^{kN}).
\end{equation}
Since $U^\circ$ is a series in $t$, \eqref{eq:exact} places each $U_i$
modulo $u^{kN}$ in the image of
\[
 \C[z]/(z^N)\longrightarrow\C[[u]]/(u^{kN}),\qquad z\longmapsto t .
\]
A lowest term of degree $j<N$ has order $kj<kN$ after substitution,
so the map is injective. For $k>1$ the image is proper, but
\eqref{eq:exact} is precisely the membership statement needed here.

Set $b=(2,1,\ldots,1)$, so $bW=\PP$, and use
\[
 E=\sum_h p_hs_h\partial_{s_h},\qquad
 \Lambda(v)=\frac1n\sum_{i=1}^n v_i-v_n,\qquad
 K_c=[s^c]\bigl(\exp(b\widehat U)\,E\Lambda(H\widehat U)\bigr).
\]
Here $b$ is a row vector, $p=(p_h)_h$ is a column vector and
$c\in\Z_{\ge0}^{n-1}$.
Write $\lambda^c=\prod_{h=1}^{n-1}\lambda_h^{c_h}$ and $a^b=a_1^2a_2\cdots a_n$.
Put $\mathcal C=\{c:p^{\mathsf t}c=\PP,\ c_{n-1}>0\}$.

\begin{proposition}\label{p:cut}
For a solution with $L>0$ and $r=0$,
\begin{equation}\label{eq:cut}
 \sum_{c\in\mathcal C}\lambda^c K_c
 =\frac{(-1)^n}{a^b}M,\qquad
 M=\frac{\PP(D_1-1)}{n}>0 .
\end{equation}
For any prime the minimum valuation among $M$ and the nonzero
$K_c$ with $c\in\mathcal C$ must occur at least twice.
\end{proposition}
\begin{proof}
Since $x^b=x_1^2x_2\cdots x_n$ is divisible by every $x_j$ for
$1\le j\le n$, each $x^b\,\dd x_j/x_j$ is a polynomial multiple of
$\dd T$ and has zero residue at $u=0$. Divide the vector of these
differentials by $a^b$ and apply $\Lambda H$. The term in
$\dd t/t$ from $-W$ vanishes since $\Lambda(HW)=0$. Thus
\[
 \Res_{u=0}t^{-\PP}\exp(bU)\,\dd\Lambda(HU)=0 .
\]
Using \eqref{eq:exact} together with $\Lambda(He_1)=D_1/n$ and
$U^\circ=O(u^{k\delta})$, we can write the differential as
\[
 t^{-\PP}\exp(bU^\circ)\,\dd\Lambda(HU^\circ)
   -\frac{\PP\tau}{n}\frac{\dd t}{t}+O(u^{k\delta-1})\,\dd u .
\]
Indeed the derivative of the error in \eqref{eq:exact} has order at
least $kN-1$. Also $\exp(bU)-\exp(bU^\circ)=O(u^{k\PP})$ and
$\dd\Lambda(HU^\circ)=O(u^{k\delta-1})\,\dd u$. For the correction
term use $\exp(bU)=1+O(u^{k\delta})$. The resulting error has zero
residue since $k\delta\ge1$.

Under $s_h=\lambda_h t^{p_h}$ we have $\dd s_h/s_h=p_h\,\dd t/t$,
so the first term becomes
\[
 \sum_{c\in\Z_{\ge0}^{n-1}}\lambda^c K_c\,
       t^{p^{\mathsf t}c-\PP}\frac{\dd t}{t}.
\]
Every nonzero power $t^m$ gives an exact differential
$t^m\dd t/t=\dd(t^m)/m$, while $\Res_{u=0}\dd t/t=k$.
Only pairs $i<j=n$ survive in $\Lambda\Psi$, so every monomial of
$\Lambda(H\widehat U)$ is divisible by $s_{n-1}$. Taking residues
and cancelling $k$ now gives \eqref{eq:cut}.
Also $D_1=q+\sum_{j=2}^n jg_j>1$.
At any extension of a prime valuation to the cyclotomic field
all phase factors are units by \eqref{eq:torsion}.
A unique term of minimum valuation cannot cancel.
\end{proof}

\begin{remark}[Normalization check]
For a check of \eqref{eq:cut} independent of the cubic proof, let
$x=x_1$ have any degree $k>0$ and take $x_2=x^4-2x$.
The first exceptional pair in Theorem~\ref{t:main} with scalar one satisfies
\eqref{eq:thue} with $\xi=1$ by substitution. Its unit is
$\beta^5(\beta-x_2)$, by division by $f$.
Here $W=(1,4)$, $\PP=6$ and $t\sim\omega/x$ with $\omega^8=-1$.
Thus $a_1=\omega$, $a_2=\omega^4$ and $\lambda_1^2=\omega^{-6}=1/a^b$.
The defining equation gives
$\widehat U=(3/8,-1/2)^{\mathsf t}s_1+O(s_1^2)$, whence
$\Lambda(H\widehat U)=s_1+11s_1^2/8+O(s_1^3)$ and $K_{(2)}=9$.
Both sides of \eqref{eq:cut} are $9\omega^{-6}$.
\end{remark}

\section{The remaining degree vectors}\label{s:finish}
For $Q_1,Q_2,Q_3,P_1,P_2,P_3$, the set $\mathcal C$ is empty,
already contradicting \eqref{eq:cut}. For instance in $Q_2$ one needs
$16c_1+36c_2=112$ with $1\le c_2\le3$, which is impossible.
For the other rows the complete calculation is in Table~\ref{tab:coeff}.
In each row group the smallest entry among the valuation of $M$ and
the valuations in the last column occurs just once. This proves
Theorem~\ref{t:main} for $d\ge4$.

\begin{table}[htbp]
\centering\small
\caption{All coefficients with $p^{\mathsf t}c=\PP$ and $c_{n-1}>0$.}
\label{tab:coeff}
\begin{tabular}{@{}cccrr@{}}
\toprule
Row&$v_3(M)$&$c$&$K_c$&$v_3(K_c)$\\\midrule
$Q_4$&$-1$&$(4,1)$&$1463/256$&0\\\midrule
$Q_5$&1&$(0,4)$&$1496/125$&0\\
&&$(2,3)$&$9024/625$&1\\
&&$(4,2)$&$14916/3125$&1\\
&&$(6,1)$&$195228/78125$&2\\\midrule
$P_4$&0&$(0,0,4)$&$606112/10125$&$-4$\\
&&$(2,3,2)$&$4245674/140625$&$-2$\\
&&$(5,1,2)$&$3151598086/854296875$&$-7$\\\midrule
$S_1$&3&$(2,3,3,1)$&$166603112/703125$&$-2$\\
&&$(6,0,3,1)$&$318482199/500000000$&4\\\midrule
$S_2$&0&$(0,0,0,4)$&$32069872/27783$&$-4$\\
&&$(2,3,4,1)$&$13128032/107163$&$-7$\\
&&$(9,4,0,1)$&$493522450825300/50039642934603$&$-11$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Finite verification of the coefficients}
For each $c$ one can work in $\Q[s]/(s_h^{c_h+1}:1\le h<n)$.
Start at $U^{(0)}=0$, replace $U^{(a)}$ by
$U^{(a+1)}=H^{-1}\Psi(U^{(a)},s)$ for $|c|=\sum c_h$ steps, and
extract the coefficient in Proposition~\ref{p:cut}. Both logarithms
and exponentials can be cut off at degree $|c|$ in their arguments of
positive order. To list the $c$, subtract $p_{n-1}$ from the weight,
enumerate the remaining nonnegative partitions successively from
$0$ to the integer part of the remaining weight divided by $p_h$,
and add back the reserved last component.

We give a second formula, used in the accompanying verification script,
so that no iteration of implicit series is required. It is a logarithmic
version of multivariate Lagrange inversion \cite{Good}.
Use $y_{ij}=y_i\cdots y_{j-1}$ and write
\[
 F=-\sum_{i<j}(m_j-m_i)H^{-1}(e_i-e_j)\log(1-y_{ij}),\quad
 B_h=F_h-F_{h+1},\quad R=\Lambda(HF).
\]
Let $D_h=y_h\partial_{y_h}$ in this calculation only, $DR$ the row of
these derivatives, and $J_{hj}=\delta_{hj}-D_jB_h$. Then
\begin{equation}\label{eq:good}
 K_c=[y^c]\exp(bF+c^{\mathsf t}B)\,(DR)\adj(J)p .
\end{equation}
Indeed $s_h=y_h\exp(-B_h)$ has a formal inverse and gives
$\widehat U=F(y(s))$. Logarithmic differentiation gives
$(Ey_h/y_h)_h=J^{-1}p$. A constant term under this substitution
acquires the factor $\det J$. To see this, multiply a Laurent monomial
by $\bigwedge_h\dd s_h/s_h$. For any nonconstant monomial this form
is exact, as is seen by omitting the differential of one variable
with nonzero exponent and dividing by that exponent, up to sign.
Its pullback therefore has zero residue. For the constant monomial
use $\det J(0)=1$. Applying this rule with the factor $s^{-c}$
proves \eqref{eq:good}.

For example in $Q_5$ take $c=(2,3)$ and write $y_1=z,y_2=v$.
The three columns multiplying $\log(1-z),\log(1-v),\log(1-zv)$
in $F$ are respectively
\[
 (-9/80,1/8,0)^{\mathsf t},\quad
 (-1/40,-3/20,1/5)^{\mathsf t},\quad
 (-11/40,-1/20,2/5)^{\mathsf t}.
\]
For each column use $D_j\log(1-y_{il})=-y_{il}/(1-y_{il})$
if $i\le j<l$, and zero otherwise. Here $R=-\log(1-v)-2\log(1-zv)$.

With $Z=z/(1-z)$, $V=v/(1-v)$ and $C=zv/(1-zv)$ we obtain
\begin{align*}
 e^{bF+c^{\mathsf t}B}&=(1-z)^{-1/5}(1-v)^{-4/5}(1-zv)^{-2},\\
 (DR)\adj(J)p&=2V+\tfrac{36}5 C-\tfrac95 ZV ,
\end{align*}
where $ZV=C(1+Z+V)$. The three contributions to $[z^2v^3]$ are
$5028/625$, $11448/625$ and $-7452/625$, giving $9024/625$.
This calculation retains the nonadjacent factor $1-zv$.

\section{The cubic case by three polynomial divisions}\label{s:cubic}
We use only Sections~\ref{s:units}--\ref{s:height} up to
Proposition~\ref{p:height}. Write $x=x_1$, $y=x_2$ and
$f(S)=S(S-x)(S-y)+1$. For a nontrivial solution take $r=0$ as in
Lemma~\ref{l:r} and normalize $m_1=0$. Let $g=m_2=g_2$.
By \eqref{eq:di}--\eqref{eq:row} and Proposition~\ref{p:height},
\[
 m_0=1+q+2g,\qquad (q+2g)d_1=(q-g)d_2,\qquad
 qd_2+1\le d_1+3d_2<4d_2 .
\]
Thus $1\le g<q\le3$. The unit representation gives
\[
 P(S)=S^{1+q+2g}(S-y)^g\equiv\lambda^{-1}(X-SY)\pmod f,
\]
so the coefficient of $S^2$ in its remainder must vanish.

To compute that coefficient, put $c_j=[S^2](S^j\bmod f)$. Then
$c_0=c_1=0$, $c_2=1$, and
\[
 c_{j+3}=(x+y)c_{j+2}-xyc_{j+1}-c_j\qquad(j\ge0).
\]
Expanding $(S-y)^g$ gives the following three rows.
\[
\begin{array}{@{}cccl@{}}
\toprule
(q,g)&d_2/d_1&[S^2](P\bmod f)&\text{Expanded coefficient}\\
\midrule
(2,1)&4&c_6-yc_5&x^4-2x-y\\
(3,1)&5/2&c_7-yc_6&x^5-3x^2-2xy-y^2\\
(3,2)&7&c_{10}-2yc_9+y^2c_8&(y-x)(y+4x-x^7)-6x^5+10x^2\\
\bottomrule
\end{array}
\]
In the last row, $y-x$ would divide $6x^5-10x^2\ne0$.
This is impossible since $\deg(y-x)=7d_1>5d_1$.

In the middle row, also considered in \cite[Lemma~7]{Z3},
$Z=(x+y)/x$ satisfies $Z^2=x^3-2$. Thus $Z\in\C[T]$ by integral
closedness and $\gcd(Z,x)=1$. Differentiation gives $2ZZ'=3x^2x'$,
so $Z\mid x'$. This contradicts $\deg Z=3d_1/2>d_1-1$.

In the first row $y=x^4-2x$ and division gives
\[
 S^5(S-y)\equiv 1-x^3-(x^8-3x^5+3x^2)S\pmod f .
\]
Each $\beta-x_i$ has norm $-1$ in degree three. Thus $P(\beta)$
has norm one and $\lambda^3=\xi$. If the original distinguished
index was one, the transformation in Lemma~\ref{l:r} is
\[
 (x,y,X,Y)\longmapsto(-x,y-x,X-xY,Y).
\]
Undoing it gives $y=x^4+3x$ and the second pair in
Theorem~\ref{t:main}. Both pairs have nonconstant $Y$. For fixed
$x$ the two values of $y$ differ by $5x\ne0$, and each pair has three
distinct scalar multiples with $\lambda^3=\xi$. This completes the
proof of Theorem~\ref{t:main}.

In \cite[p.~291, Conjecture~1]{Z3}, the parameters $\kappa,\lambda$
correspond to our $x,y$. Substituting the two values of $y$ gives
the negatives of our representatives, and the scalars correspond by
$a=-\zeta$ since $\zeta^3=-\xi$.

\section{A diameter criterion for units and its application}\label{s:int}
We now prove the second main result. Only Lemma~\ref{l:cut} is
needed from the preceding sections for the unit theorem.
For the sign $-1$, Shapira \cite[Theorem~4.14 and Section~5]{S}
treats centers with pairwise gaps bounded below by a fixed positive
multiple of the size of the center vector. In degree three, Dang,
Gargava and Li \cite[Proposition~3.4]{DGL3} obtain generation when both
successive gaps are sufficiently large. In higher degree they bound
the index under spacing and partition hypotheses
\cite[Section~1.3.2 and Proposition~3.8]{DGL}. For an earlier index
bound under a primitivity hypothesis see \cite[Theorem~2.1]{HLPT}.

The following theorem gives index one for either sign using only the
diameter. In particular, some gaps may stay equal to one.
The irreducibility assertion is classical \cite[p.~453]{JL}.
We include a proof using the same root estimates as for the units.

\begin{theorem}\label{t:diam}
Let $d\ge2$, let $a_0,\ldots,a_{d-1}$ be distinct rational integers, and
put $D=\max_{i,j}|a_i-a_j|$. If $D\ge 2(4d)^{2d}$, then for either
$\epsilon=\pm1$ the polynomial
\[
 f_a(S)=\prod_i(S-a_i)+\epsilon
\]
is irreducible and totally real. For a root $\theta$, any $d-1$
of the units $\theta-a_i$ form a basis of
$\Z[\theta]^\times/\{\pm1\}$.
\end{theorem}
\begin{proof}
Each $a_i$ is at distance at least $D/2$ from some center.
At the endpoints of the interval $[a_i-4/D,a_i+4/D]$
the product has opposite signs, and its absolute value at either endpoint is at least
\[
 (4/D)(D/2-4/D)(1-4/D)^{d-2}>1
\]
by Bernoulli's inequality. The disjoint intervals therefore
give all roots $\theta_i$. Across any nonempty proper cut of the
centers there is a pair at distance at least $D/2$. This follows by
considering the two extreme centers, and a point on the other side
if both extremes are on the same side. In a monic integral
factorization $f_a=gh$ take such a pair with $g(\theta_i)=h(\theta_j)=0$.
Then $|g(a_j)|\ge(D/2-4/D)(1-4/D)^{d-2}>1$,
contrary to $g(a_j)\mid\epsilon$.

Take $w_{ij}=\log|a_i-a_j|$ off the diagonal and $w_{ii}=0$.
All cut weights are at least $\log(D/2)$. The matrix
$M_{ij}=\log|\theta_i-a_j|$ has zero row and column sums by the
root equations and norms. Write
$M=-L_w+R$. For $i\ne j$, $|R_{ij}|\le8/D$ by the root bounds.
Since $R$ has zero row sums, for any real vector $z$,
\begin{equation}\label{eq:error}
 \|Rz\|_\infty\le 8(d-1)(\max z_i-\min z_i)/D .
\end{equation}
Suppose $Mz=0$ for a nonconstant $z$. Let $\alpha>0$ be its largest
consecutive gap after sorting, and $A$ the indices above this gap.
Then $\sum_{i\in A}(L_w z)_i\ge\alpha\log(D/2)$,
while $|\sum_{i\in A}(Rz)_i|\le8d(d-1)^2\alpha/D$ by
\eqref{eq:error}, a contradiction. Hence $M$ maps onto the
zero-sum space.

For a unit of the order let its vector of logarithms of absolute
conjugates be $Mz$, with one coordinate of $z$ pinned at zero.
Use Lemma~\ref{l:cut} and divide by the powers of $\theta-a_i$
with exponents $m_i$ from that lemma. The new unit has logarithm
vector $Me=v+Re$ with $\|Re\|_\infty\le4(d-1)^2/D$.
Let its representative be $P(\theta)$ for $P\in\Z[S]$ of degree $r<d$.
If $r\ge1$, choose $J$ of size $r+1$ by \eqref{eq:margin}.
Each difference satisfies
$\log|\theta_i-\theta_j|\ge w_{ij}-16/D$.
Interpolation as in Proposition~\ref{p:units} now gives
\[
 1\le|[S^r]P|
 \le d\exp\left(-\frac{\log(D/2)}{2d}
             +\frac{4(d-1)^2+16(d-1)}D\right)<1 .
\]
Indeed the first exponential factor is at most $1/(4d)$ and the
remaining exponent is less than $1$. Thus $P$ is a constant unit.
The rank calculation and $\prod_j(\theta-a_j)=-\epsilon$ prove
the basis assertion.
\end{proof}

\begin{corollary}\label{c:index}
Let the centers $x_i\in\Z[T]$ be distinct with some nonconstant
difference. For $f=\prod(S-x_i)+\epsilon$ with $\epsilon=\pm1$,
a root $\beta$, and its specialization $\beta_t$, one has
\[
 \Z[\beta_t]^\times=(\Z[T,\beta]^\times)_t
\]
for every sufficiently large positive integer $t$, effectively.
\end{corollary}
\begin{proof}
The proof of Lemma~\ref{l:root} works with $-\epsilon$ in place of
$-1$. The centers are eventually distinct with diameter exceeding
the bound of Theorem~\ref{t:diam}. A threshold follows from elementary
bounds on roots of their differences and on the growth of a
nonconstant difference. Every generator in that theorem specializes
from a unit, and specialization preserves inverses.
\end{proof}

This answers \cite[Problem~2.6]{AMZ} for these split pencils.
We spell out the other hypotheses of the specialization theorem.
The polynomial $f$ is monic and irreducible, and there are
$d$ real roots for all large $t$. The required $d-1$ multiplicatively
independent units in \cite[Assumption~1.1(1)]{AMZ2} are supplied by
$\beta-x_j$ with one omitted, by their degree vectors.
For Assumption~1.1(2), all roots lie in $\Q((1/T))$ by the simple-root
lifting argument. An algebraic number in this field belongs to $\Q$,
for differentiation of its minimal polynomial makes its derivative
zero. Any algebraic number in the group generated by the conjugates
of a function unit is therefore rational. Both it and its inverse are
integral over $\Z[T]$, so it is $\pm1$.

\begin{proof}[Proof of Theorem~\ref{t:integer}]
Use $\epsilon=1$ and the plane of coefficient vectors
$(X,-Y,0,\ldots,0)$ in the power basis of $\beta$. It is a proper
linear subvariety as $d\ge3$. By \cite[Theorem~1.2]{AMZ2} and
Corollary~\ref{c:index}, for all sufficiently large positive integers
$t$ every integral norm-one solution in this plane comes by
specializing a solution in the same plane over $\Z[T]$.
The norm is exactly $F_T(X,Y)$. Apply Theorem~\ref{t:main}.
For a trivial pair the scalar is integral by the constant coordinate.
In a cubic exception a nonzero coefficient of the integral representative
forces the scalar to be rational, so its cube being one implies it is one.
Conversely the listed integral pairs specialize to solutions.
One may take the maximum of the threshold in
Corollary~\ref{c:index} and the one in the specialization theorem.
Both are effective.
\end{proof}

The dependence on the family in Theorem~\ref{t:integer} is necessary.
Fix an integer $A\ge100$ and take $x_1=T$, $x_2=T^4-T-A$.
Neither exceptional polynomial identity holds, yet at $t=A$ the
first cubic family gives the additional integral pair
$(1-A^3,A^8-3A^5+3A^2)$. The diameter $A^4-2A$ already exceeds
$2\cdot12^6$, so the unit basis in Theorem~\ref{t:diam} is available
at this point. Varying $A$ keeps both degrees fixed.

\begin{remark}
Under the hypotheses of Theorem~\ref{t:integer} with $d\ge4$,
for all sufficiently large positive integers $t$ the same reasoning yields the version
$\prod_i(X-x_i(t)Y)-Y^d=\pm1$ with the trivial pairs allowed by the sign.
Over $\C[T]$ multiply $X$ and every $x_i$ by a common $c$ with $c^d=-1$
to reduce to \eqref{eq:thue}. Use $\epsilon=-1$ for specialization.
For right side $-1$, in odd degree negate the element. In even degree
multiply it by $\beta$, of norm $-1$, apply \cite[Theorem~1.2]{AMZ2} on the plane
spanned by $\beta,\beta^2$, and divide by the function unit $\beta$.
Both operations commute with specialization.
\end{remark}

\clearpage
\section*{Supplementary appendix: Effective lifting for split Thue equations}
\addcontentsline{toc}{section}{Supplementary appendix: Effective lifting for split Thue equations}
\begin{quote}\textbf{Supplementary abstract.} Fix one center at zero and let the others be integral polynomials
of positive, strictly increasing degrees. We prove that every integral solution
with right side one at a sufficiently large positive integer is the
value of a polynomial solution. We first obtain the required unit
basis by interpolation for a unit and its inverse. We then give two
derivations for arbitrary leading coefficients, one using the corrected
specialization theorem of Amoroso, Masser and Zannier and the other
applying their underlying bounded-height theorem directly. For monic
centers we give a separate proof using Matveev's bound and a uniform
estimate for Laurent expansions. The lifting proofs do not use the
classification of polynomial solutions.\end{quote}
\appendix

\begin{supptheorem}\label{t:lift}
Let $n=d-1$, $d\ge3$, $x_0=0$ and $x_i\in\Z[T]$ with
$0<d_1<\cdots<d_n$, where $d_i=\deg x_i$. Put
\[
 f(S)=\prod_{i=0}^n(S-x_i)+1,\qquad
 F_T(X,Y)=\prod_{i=0}^n(X-x_iY)+Y^d .
\]
There is an effective $t_0$ depending on the fixed polynomials such that,
for every integer $t\ge t_0$, each integral solution of $F_t=1$
comes from a solution of $F_T=1$ in $\Z[T]^2$ by evaluation at $T=t$.
\end{supptheorem}
This is the lifting step of Theorem~1.2 of the main paper.
Section~\ref{s:unit} proves the unit statement needed here directly
for the given polynomial family. The more general diameter criterion
of Theorem~8.1 of the main paper allows some bounded gaps.
The two proofs in Section~\ref{s:general} share the same height input.
Section~\ref{s:monic} uses only Section~\ref{s:unit} and a lower bound
for linear forms in logarithms. All implied constants are effective
and may depend on the fixed polynomials and $d$.

\section{A direct unit argument on the family}\label{s:unit}
Set $w_{ij}=\deg(x_i-x_j)=d_{\max(i,j)}$ for $i\ne j$, $w_{ii}=0$,
$S_i=\sum_j w_{ij}$, and $D_i=\prod_{j\ne i}(x_i-x_j)$.
Over $u=1/T$ the substitution $S=x_i+Z/D_i$ gives
\begin{equation}\label{eq:local}
 1+Z\prod_{j\ne i}\left(1+\frac{Z}{D_i(x_i-x_j)}\right)=0 .
\end{equation}
There is a unique solution $Z=-1+O(u)$ at $u=0$, giving a root
$\beta_i$ of $f$ in $\Q((u))$. These are convergent branches.
For effectivity choose a disk about $u=0$ of rational radius on which
the rational coefficients $1/(D_i(x_i-x_j))$ are bounded by
$1/(16d)$. On $|Z|=2$ the perturbation of $1+Z$ is bounded by
$2((1+1/(8d))^{d-1}-1)<1$. Rouch\'e's theorem gives a single simple
root inside, real for real $u$ by uniqueness.
Consequently, for all large positive $t$ the roots
$\theta_i$ obtained at $u=1/t$ are real and satisfy
$\theta_i=x_i(t)+O(t^{-S_i})$. These expansions and all lower bounds
on their leading terms are effective, by polynomial coefficient bounds.

Both $f$ over $\Q(T)$ and $f_t$ over $\Q$ for sufficiently large $t$
are irreducible. Indeed any nontrivial monic factorization $gh$ can
be taken over $\Z[T]$ or $\Z$, respectively. Take a root belonging
to $h$ near center $j$. Then $g(x_j)$ has positive degree in the
function case, or $|g(x_j(t))|>1$ in the integer case because every
cross difference tends to infinity. Both contradict divisibility of $1$.

\begin{supplemma}\label{l:index}
For all sufficiently large positive integers $t$, any $d-1$ factors
$\theta-x_j(t)$ for a root $\theta$ of $f_t$ generate
$\Z[\theta]^\times$ freely modulo $\{\pm1\}$.
\end{supplemma}
\begin{proof}
Let $\mathcal L$ have diagonal $S_i$ and off-diagonal $-w_{ij}$.
The log matrix $M_{ij}=\log|\theta_i-x_j(t)|$ has zero row and column
sums by the root equations and norms. It satisfies
\[
 M=-(\log t)\mathcal L+O(1)
\]
entrywise, including the diagonal. The quadratic form
$E(z)=\sum_{i<j}w_{ij}(z_i-z_j)^2$ of $\mathcal L$ has kernel the
constant vectors. Pin the last coordinate at zero. The restricted
$\mathcal L$ maps this space isomorphically onto the zero-sum space.
The same is true of $M$ for large $t$ by the displayed estimate.
For instance the inverse of a fixed principal minor of $\mathcal L$
gives a numerical perturbation threshold.

Let $Mz$ be the vector of log absolute conjugates of any unit,
with $z$ pinned as above. Choose a pinned integral vector $m$
minimizing $E(e)$ for $e=z-m$. This is possible by positive definiteness.
Rounding $z$ coordinate by coordinate shows that
$E(e)\le\sum_{i<j} w_{ij}$, so $e=O(1)$ uniformly in the unit.
Comparing with $e\pm \mathbf e_i$ for each coordinate vector $\mathbf e_i$ gives
$|(\mathcal L e)_i|\le S_i/2$. For the pinned coordinate,
subtract a constant vector to restore the constraint.
After dividing the unit by the corresponding powers of $\theta-x_j(t)$
the new log vector is $Me$. Thus both the reduced unit and its inverse
have conjugate absolute values $\ll t^{S_i/2}$ at index $i$.
It is essential to solve $Mz$ exactly before taking the nearest vector.

For either reduced element let $P(\theta)$ be its representative
of degree at most $n$ in $\Z[S]$. For each integer $0\le h<n/2$,
interpolation gives the integer
\[
 [S^n](S^h P\bmod f_t)=
 \sum_{i=0}^n\frac{\theta_i^h P(\theta_i)}{f_t'(\theta_i)}.
\]
Here $|f_t'(\theta_i)|\asymp t^{S_i}$. The summands for $i>0$
are $\ll t^{h d_i-S_i/2}=o(1)$ since $S_i\ge n d_i$.
For $i=0$ use $\theta_0=O(t^{-S_0})$. Thus every such integer is zero
when $t$ is large, uniformly in the unit. Inducting on $h$, the
preceding vanishing makes the current $S^hP$ have degree at most $n$,
so $[S^{n-h}]P=0$. This eliminates the highest $\lceil n/2\rceil$
coefficients of each representative, leaving degree at most
$\lfloor n/2\rfloor$. Their product has
degree less than $d$ and is congruent to one, hence equals one.
The reduced unit is $\pm1$. The matrix rank and
$\prod_j(\theta-x_j(t))=-1$ finish the proof.
\end{proof}

\section{Lifting for general leading coefficients}\label{s:general}
Let $\beta$ be a root of $f$. At each sufficiently large $t$ fix a
specialization of the splitting field above $T=t$, and write
$\theta=\beta_t$. As $f_t$ is irreducible of degree $d$, its $d$
distinct roots are precisely the conjugates of $\theta$.
The factors $\beta-x_j$ are units over $\Z[T]$ since their product is
$-1$. Lemma~\ref{l:index} shows that
\begin{equation}\label{eq:index}
 \Z[\beta_t]^\times=(\Z[T,\beta]^\times)_t .
\end{equation}
This equality concerns the indicated orders. A bounded index alone
would not justify this step.

\subsection{The corrected specialization theorem}
Use \cite[Theorem~2.2]{AMZ} as stated in
\cite[Assumption~1.1, Theorem~1.2 and Section~10]{AMZ2}.
All $d$ roots are eventually real, so the required number of independent
units is $d-1$. The conjugate degree matrix of $\beta-x_j$ is
$-\mathcal L$. Its rank supplies these units.
The splitting field embeds in $\Q((u))$. Every element of that field
algebraic over $\Q$ belongs to $\Q$, as differentiation of its
minimal polynomial shows. If it is a product of powers of conjugates of
a function unit, it and its inverse are integral over $\Z[T]$.
A rational constant integral over $\Z[T]$ is in $\Z$ by evaluating
its monic relation at $T=0$. Thus the constant must be $\pm1$.
This checks the second hypothesis even for products from different units.

The coefficient plane $(X,-Y,0,\ldots,0)$ in the power basis is a
proper linear subvariety defined over $\Q$ since $d\ge3$.
The norm on it is $F_T(X,Y)$. Take the maximum of the threshold in
Lemma~\ref{l:index} and the effective threshold in the specialization
theorem. By \eqref{eq:index} every integral solution beyond that
maximum lifts to the same plane over $\Z[T]$, proving
Theorem~\ref{t:lift}.
The odd degree and primitivity conditions of \cite[Theorem~1.3]{AMZ2}
are not hypotheses of the theorem used here.

\subsection{Direct application of the bounded-height theorem}
This argument specializes the construction of \cite[Section~4]{AMZ}
to the coefficient plane. We use \cite[Theorem~1.3, p.~2601]{BH},
restated in \cite[Theorem~4.1]{AMZ}. In the preprint of \cite{BH}
the result is Theorem~1.2, and effectivity is made explicit on p.~4.

Let $K$ be the splitting field of $f$ over $\Q(T)$. Let $C$ be the
smooth projective curve with function field
$F=\overline{\Q}K$ over $\overline{\Q}$, using the chosen Laurent
expansions at infinity. In $(F^\times)^d$ take
\[
 \Gamma=\langle(-1,\ldots,-1),\,u_0,\ldots,u_n\rangle,\qquad
 u_j=(\beta_i-x_j)_{i=0}^n .
\]
For every nonzero character of the torus, each element of the
character image of $\Gamma$ belongs to $K^\times$ and is a product
of powers of these coordinates and a sign. If constant, it lies in
$K\cap\overline{\Q}=\Q$. Both it and its inverse are integral over
$\Z[T]$, so it is $\pm1$. Conversely every torsion element is constant.
This verifies the constant-free hypothesis of \cite{BH}.

Let $V$ be the intersection of the torus with the linear span of
$\one$ and $(\beta_i)_i$. Its equations are the three-row minors of
the matrix with columns $\one,(\beta_i)_i,(z_i)_i$. Away from infinity
and the zeros of $\operatorname{disc}_S f$ the roots are distinct,
and all $\beta_i-x_j$ and their inverses are regular. The same equations
therefore define the required specialized plane in the torus.

Given an integral solution at a sufficiently large $t$, choose
$P\in C(\overline{\Q})$ above $t$ and label the roots
$\theta_i=\beta_i(P)$. By Lemma~\ref{l:index}, the unit $X-\theta_0Y$
is a signed product of the $\theta_0-x_j(t)$. Applying each embedding
gives the same sign and exponents at every conjugate. Hence for some
$\gamma\in\Gamma$,
\[
 \gamma(P)=(X-\theta_iY)_i\in V_P .
\]
If $\gamma\notin V$, the bounded-height theorem bounds $h_C(P)$
effectively and uniformly in $\gamma$, for a height associated to a
divisor of degree one. With $\nu=\deg(T:C\to\mathbb P^1)$, apply
Lemma~3.3 of the preprint of \cite{BH} to $(1,T)$ to obtain
\[
 \log t=h(1:t)=\nu h_C(P)+O(1+\sqrt{h_C(P)}) .
\]
Here $h_C$ may be chosen nonnegative. Thus $t$ is effectively bounded,
and the excluded finite fibers can also be absorbed into the threshold.

Consequently $\gamma\in V$ for every such solution beyond the threshold.
In the quotient by $f$, reduce the corresponding product of powers
with its sign to $Q(S)\in\Z[T][S]$ of $S$-degree less than $d$.
Negative powers are integral because each inverse is minus the product
of the other factors. Since $(Q(\beta_i))_i=\gamma\in V$, there is
a linear polynomial over $F$ agreeing with $Q$ at the $d$ distinct
roots. Thus $Q=A-BS$ with $A,B\in\Z[T]$. Its norm is a constant unit,
hence one by specialization. The distinct specialized roots give
$A(t)=X$, $B(t)=Y$. This proves Theorem~\ref{t:lift} again.

\section{A separate proof for monic centers}\label{s:monic}
In this section assume that every $x_j$ with $j>0$ is monic.
We retain Lemma~\ref{l:index} and replace the specialization and
bounded-height theorems with a logarithmic lower bound and a local
argument. The degrees and coefficients of all parameter polynomials remain fixed.

\subsection{A logarithmic bound on the exponents}
The case $Y=0$ is immediate. For $Y\ne0$ set $\eta_i=X-\theta_iY$.
Their product is one, so each $\eta_i$ is a unit of the corresponding
order. Apply Lemma~\ref{l:index} at one root and take all conjugates.
There is a common sign and an integer vector $m$ with $m_n=0$ such that
\[
 \eta_i=\pm\prod_{k=0}^n(\theta_i-x_k(t))^{m_k},\qquad
 B=\max(2,\|m\|_\infty).
\]
Choose $r$ with $|\eta_r|=\min_i|\eta_i|\le1$. For $i\ne r$ put
$\delta_i=\theta_r-\theta_i$. Then $|\delta_i|\gg t$ and
$|\eta_i|=|\eta_r+\delta_iY|\asymp|\delta_i Y|$,
uniformly for $|Y|\ge1$. In particular
$|\eta_r|\ll (t|Y|)^{-(d-1)}$. The pinned inverse of $M$ has norm
$O(1/\log t)$, and all positive log absolute conjugates are at most
$\log|Y|+O(\log t)$. Their sum balances the negative entry. Hence
\begin{equation}\label{eq:size}
 B\log t\ll\log|Y|+\log t .
\end{equation}
Choose distinct $i,j$ different from $r$, possible for $d\ge3$.
For $R_t=\eta_i\delta_j/(\eta_j\delta_i)$ one has
\begin{equation}\label{eq:small}
 0<|1-R_t|
 =\frac{|\eta_r|\,|\delta_i-\delta_j|}{|\eta_j\delta_i|}
 \ll(t|Y|)^{-d}.
\end{equation}
Indeed $|\delta_i-\delta_j|\le|\delta_i|+|\delta_j|$.
Thus $R_t>0$ for large $t$. Express it as the product of
$|\delta_j/\delta_i|$ and the powers with exponents $m_k$ of
$|(\theta_i-x_k(t))/(\theta_j-x_k(t))|$ for $k<n$.

There are at most $d$ factors in the real splitting field of $f_t$,
of degree $D_t\le d!$.
Each has logarithmic height $O(\log t)$, since the roots are algebraic
integers with all conjugates polynomially bounded in $t$ and the
usual height inequalities apply to differences and quotients.
Their real logarithms are also $O(\log t)$ by the root expansions.
Omit factors equal to one and terms with zero exponent. For every
remaining base $\alpha$ one can therefore take
$A_\alpha=C_0\log t\ge\max\{D_t h(\alpha),|\log\alpha|,0.16\}$
with a common effective $C_0$. The exponents are bounded by $B$.
Matveev's bound \cite{M}, in the form \cite[Theorem~9.4]{BMS}, gives
\[
 \log|1-R_t|\ge -C(\log t)^d(1+\log B)
\]
with effective $C$. The difference is nonzero by \eqref{eq:small}. If just one base
remains, write $R_t=\alpha^b$ with $\alpha>0$ and $b\ge1$, inverting
the base if necessary. Then $|1-\alpha^b|\ge|1-\alpha|\ge t^{-C_1}$
by the height bound on $1-\alpha$ and the product formula.
Combining with \eqref{eq:size} and \eqref{eq:small}
yields $B\ll(\log t)^{d-1}(1+\log B)$, hence
\begin{equation}\label{eq:polylog}
 B\ll(\log t)^{2d-2}
\end{equation}
by $1+\log B\ll\sqrt B$.

\subsection{The first nonzero term has uniformly bounded order}
For the chosen indices and exponents form the function
\[
 R=\frac{\beta_r-\beta_j}{\beta_r-\beta_i}
 \prod_{k<n}\left(\frac{\beta_i-x_k}{\beta_j-x_k}\right)^{m_k}.
\]
This is a varying product of a fixed finite list of algebraic functions.
Its value along the chosen branches at $T=t$ is $R_t$.
Every basic factor has Laurent expansion
$\sigma u^e U(u)$ with $\sigma=\pm1$, $e\in\Z$ and
$U\in1+u\Z[[u]]$. Indeed the leading coefficients of all center
differences are $\pm1$, so the normalized reciprocals occurring in
\eqref{eq:local} have integral series. Recursion at the simple root
has derivative one at $u=0$. The same leading coefficient and
integrality properties then hold for root differences and for
$\beta_i-x_k$, including the small factor at $i=k$.

Choose an effective common radius $\rho>0$ on which every normalized
$U$ satisfies $|U-1|<1/2$. To see effectivity, first bound the
normalized center differences and their reciprocals on a small closed
disk by factoring out their leading terms and bounding the remaining
polynomial tails. In \eqref{eq:local} the root has $|Z|<2$, and the
equation bounds $|Z+1|$ by
$2((1+2\max_{i\ne j}|1/(D_i(x_i-x_j))|)^{d-1}-1)$.
This tends effectively to zero with the radius. The expressions for the
finitely many quotients now give the required radius by shrinking
the disk. The normalized logarithms vanish at zero and are uniformly
bounded on it.

Thus $R=\sigma_* u^e\exp G(u)$ with $G(0)=0$ and
$\sup_{|u|\le\rho}|G(u)|\ll B$, by summing the signed integer
multiples of these analytic logarithms. All logarithms are real
on the positive real radius. Cauchy's estimates and
\eqref{eq:polylog} give $G(1/t)=O(B/t)=o(1)$ uniformly.
Since $R_t$ tends uniformly to one by \eqref{eq:small},
the integer $e$ must be zero and $\sigma_*=1$ for all large $t$.
In particular $R(0)=1$ in the local variable $u$, whereas
$R(1/t)=R_t\ne1$ by \eqref{eq:small}. Hence $R$ is nonconstant.
Let $h\ge1$ be the order of $R-1$ at $u=0$.
Because $1+u\Z[[u]]$ is closed under products and inversion, the
first coefficient $c_h$ of $R-1$ is a nonzero integer. It is also
the first coefficient of $G$.

We give a uniform bound for $h$ to justify truncation for varying $m$.
Let $\Delta=\operatorname{disc}_S(f)$, $D=\deg_T\Delta$, and
let $K$ be the splitting field over $\Q(T)$ of degree $N\le d!$.
The function
\[
 H=\Delta\,\frac{\dd R/\dd T}{R}
\]
is nonzero and integral over $\Q[T]$. Indeed the derivative is
nonzero in characteristic zero. For a unit factor $\beta_i-x_k$ its inverse
is integral and the derivative of $\beta_i$ has denominator
$\prod_{l\ne i}(\beta_i-\beta_l)$.
For a logarithmic derivative of a root difference a summand requires
at most one more such difference in the denominator. The squared
Vandermonde product $\Delta$ therefore clears every denominator.
The integer exponents enter linearly.
At each conjugate, a logarithmic derivative of a nonzero Laurent series
is $O(1/T)$ for fixed $m$. Thus every conjugate of $H$ has degree
at most $D-1$. On the chosen branch its degree is exactly $D-h-1$,
since $\dd/\dd T=-u^2\,\dd/\dd u$ and $R=1+c_hu^h+O(u^{h+1})$
with $c_h\ne0$. The norm of $H$ is a nonzero polynomial, so
\[
 0\le\deg N_{K/\Q(T)}H\le N(D-1)-h,\qquad
 h\le H_0=d!(D-1).
\]
Here $D=2\sum_{i<j}w_{ij}$ is fixed by the degrees of the
centers. The estimate is independent of the exponents.

Take $\rho\le1$ and $C_2$ so that $|G(u)|\le C_2 B$ on
$|u|\le\rho$. Since $G=\log R$ near zero, its first term is
$c_hu^h$ with $|c_h|\ge1$. Cauchy's estimates give, for $t\ge2/\rho$,
\[
 \left|G(1/t)-c_ht^{-h}\right|
 \le C_2B\sum_{j\ge h+1}(\rho t)^{-j}
 \le 2C_2B\rho^{-(H_0+1)}t^{-h-1}.
\]
By \eqref{eq:polylog} the last expression is at most $t^{-h}/2$
for all sufficiently large $t$, uniformly in the exponents and the
finitely many choices of $r,i,j$.
Since $G(1/t)$ is real and tends to zero,
$|1-R_t|\ge t^{-H_0}/4$ for all such $t$.
By \eqref{eq:small}, $\log|Y|\ll\log t$ and then \eqref{eq:size}
gives an effective \emph{constant} bound for $B$.

\subsection{From bounded exponents to polynomial solutions}
For each of the finitely many signs and exponent vectors, reduce the
signed product in $\Z[T][S]/(f)$ to degree less than $d$. This is
possible with integral coefficients even for negative powers.
At a solution all coefficients of degree at least two in $S$ vanish
at $T=t$, by irreducibility of $f_t$. Each nonzero coefficient polynomial
has an effective root bound. Beyond the maximum of these finitely
many bounds all higher coefficients therefore vanish identically.
The resulting unit $A-B_1 S$ has norm in $\Z[T]^\times=\{\pm1\}$,
and its value at $t$ forces this norm to be one. Uniqueness of
the remainder at $t$ gives $A(t)=X$, $B_1(t)=Y$. This proves
Theorem~\ref{t:lift} independently of the arguments of Section~\ref{s:general} when the centers are monic.

The last argument uses the leading unit coefficients of all center
differences. With general leading coefficients a product can carry
a rational leading constant depending on the entire exponent vector.
The step forcing $\sigma_*=1$ and $e=0$ then needs a different argument.
Section~\ref{s:general} covers those parameters.

\section{Application and the dependence of the threshold}
By Theorem~\ref{t:lift}, to obtain the eventual integral solutions
it suffices to retain the $\Z[T]$ pairs in Theorem~1.1 of the main
paper with right side one. For a trivial pair the scalar is a
constant coordinate and hence integral. In a cubic exception a
nonzero coefficient of the integral representative forces the scalar
to be rational, and its cube is one. It is therefore one. In even
degree both simultaneous signs of each trivial pair occur.

\begin{suppproposition}\label{p:delay}
Even among monic cubic families with $(d_1,d_2)=(1,4)$, there is no
lifting threshold depending only on the degrees. The diameter at a
specialization where lifting fails can be arbitrarily large, even
when the natural units generate the order's unit group modulo signs.
\end{suppproposition}
\begin{proof}
For an integer $A\ge100$ fix the family $x_1=T$, $x_2=T^4-T-A$.
The differences from the two exceptional centers are $T-A$ and
$-4T-A$, neither identically zero. Theorem~1.1 of the main paper
therefore gives only trivial polynomial solutions. At $t=A$, however,
$x_2(A)=A^4-2A$ and
\[
 (X,Y)=(1-A^3,\ A^8-3A^5+3A^2)
\]
is an integral solution with $Y>1$. Every trivial solution in $\Z[T]^2$ has $Y=0$ or $Y=1$ for the cubic
equation with right side one.
Thus the displayed pair does not lift. The diameter $A^4-2A$ exceeds
$2\cdot12^6$, so Theorem~8.1 of the main paper already gives the
unit basis for this order. Taking $A$ arbitrarily large proves both
assertions.
\end{proof}

The parameter $A$ varies the family. This construction does not give
unbounded exceptional specializations of a single fixed family.

\end{document}